\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Constructive Formalization of Integer Partitions, Ferrers Conjugation, Euler's Odd--Distinct Theorem, and Glaisher's Bijection in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 25, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, dependency-free Lean~4.37.1 formalization (\texttt{IntegerPartitions.lean}, namespace \texttt{IntegerPartitions}) of the foundational bijective theorems of classical integer partition theory. Working directly with sorted non-increasing lists of positive natural numbers and zero external imports, we machine-check: (i) a computable partition enumerator (\texttt{partitions n}), proved sound, complete, and duplicate-free, together with a general constructive cardinality-transfer theorem (\texttt{card\_eq\_of\_bij}) from mutual inverses on duplicate-free lists; (ii) Ferrers conjugation (\texttt{conjugate}), establishing preservation of partitions, sum preservation, length/largest-part duality, and the involution theorem \texttt{conjugate (conjugate p) = p}, yielding the equinumerosity of partitions of $n$ into parts at most $k$ and partitions into at most $k$ parts (\texttt{parts\_le\_equiv\_len\_le}); (iii) Sylvester's hook-length folding bijection between self-conjugate partitions of $n$ and partitions of $n$ into distinct odd parts (\texttt{selfConj\_equiv\_distinctOdd}); (iv) the generalized Glaisher bijection (\texttt{glaisher\_bijection}) for every modulus $d \ge 2$ between partitions of $n$ with no part divisible by $d$ and partitions with every part occurring strictly fewer than $d$ times, proved via unique $d$-adic factorization and base-$d$ digit expansion of multiplicities; and (v) Euler's Odd--Distinct Theorem (\texttt{euler\_odd\_distinct}) as the explicit $d = 2$ specialization with mutual inverses \texttt{distinctToOdd} and \texttt{oddToDistinct}. All 27 audited declarations compile under Lean~4.37.1 with zero warnings, zero \texttt{sorry}s, zero \texttt{native\_decide}, and only standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with \texttt{conjugate\_length} using only \texttt{propext}).
\end{abstract}

\noindent\textbf{MSC2020:} 05A17, 11P81.\\
\textbf{Keywords:} integer partitions, Ferrers conjugation, Euler's odd--distinct theorem, Glaisher's bijection, self-conjugate partitions, Lean~4 formalization.

\section{Introduction}
The theory of integer partitions provides one of the most celebrated laboratories for bijective combinatorics \cite{andrews1998,andrews2004,stanley2012}. Whereas Euler originally established the equality between the number of partitions of $n$ into odd parts and into distinct parts via generating functions \cite{euler1748}, later work by Sylvester \cite{sylvester1882} and Glaisher \cite{glaisher1883} replaced formal power series manipulations with explicit, reversible combinatorial maps on Ferrers diagrams and part multiplicities.

This paper accompanies a single-file Lean~4.37.1 formalization (\texttt{IntegerPartitions.lean}, namespace \texttt{IntegerPartitions}) with zero Mathlib or external package dependencies. Every definition and proof is verified directly by the Lean~4.37.1 kernel without \texttt{sorry}, custom axioms, or \texttt{native\_decide}; the verbatim verification log and \texttt{\#print axioms} audit are archived in \texttt{anc/verification.log}.

\section{Ordered Representations, Enumeration, and Cardinality Transfer}

We represent integer partitions canonically as lists of natural numbers sorted in non-increasing order, avoiding quotient types for multisets while preserving a unique canonical representative for every partition.

\begin{definition}[Non-Increasing Lists and Partitions]
The inductive predicate \texttt{NonIncreasing} characterizes lists $[a_1, a_2, \dots, a_k]$ satisfying $a_1 \ge a_2 \ge \dots \ge a_k$. A list $p : \mathrm{List}\,\mathbb{N}$ satisfies \texttt{AllPos p} if every $x \in p$ has $x > 0$. We define
\[
\mathrm{IsPartition}(n, p) \;\;:\Longleftrightarrow\;\; \mathrm{NonIncreasing}(p) \;\land\; \mathrm{AllPos}(p) \;\land\; \sum_{x \in p} x = n.
\]
We also define \texttt{maxPart p} as the maximum element of $p$ (returning $0$ for the empty list), and \texttt{sortDesc} via insertion sort (\texttt{insertDesc}), which preserves element multiplicities (\texttt{count\_sortDesc}) and sums (\texttt{sum\_sortDesc}) and always produces a non-increasing list (\texttt{sortDesc\_nonInc}).
\end{definition}

Because non-increasing lists are uniquely determined by their multiplicity function, equality between constructed partitions reduces directly to pointwise count comparisons:

\begin{lemma}[Uniqueness by Multiplicity and Cardinality Transfer]
\leavevmode
\begin{enumerate}
\item If $xs, ys : \mathrm{List}\,\mathbb{N}$ are both non-increasing and $\mathrm{count}_z(xs) = \mathrm{count}_z(ys)$ for all $z \in \mathbb{N}$, then $xs = ys$ (\texttt{nonInc\_eq\_of\_count\_eq}).
\item Let $xs : \mathrm{List}\,\alpha$ and $ys : \mathrm{List}\,\beta$ be duplicate-free (\texttt{Nodup}) lists over types with decidable equality. If $f : \alpha \to \beta$ and $g : \beta \to \alpha$ map $xs$ into $ys$ and $ys$ into $xs$ respectively, and satisfy $g(f(x)) = x$ for all $x \in xs$ and $f(g(y)) = y$ for all $y \in ys$, then $|xs| = |ys|$ (\texttt{card\_eq\_of\_bij}).
\end{enumerate}
\end{lemma}
\begin{proof}
Part~(1) proceeds by structural induction on $xs$ and $ys$: matching counts force each head element to belong to the other list, yielding mutual inequalities $a \le b$ and $b \le a$, hence $a = b$; subtracting $1$ from the count of $a$ finishes the step. Part~(2) shows that $f$ maps $xs$ injectively to a duplicate-free sublist of $ys$, proving $|xs| \le |ys|$ by element erasure (\texttt{length\_le\_of\_nodup\_subset}), and symmetrically $|ys| \le |xs|$.
\end{proof}

To count partition families directly inside Lean~4, we define the recursive bounded enumerator \texttt{partitionsBound n k}, which branches on whether the largest allowed part $k$ is included (reducing $(n, k)$ to $(n - k, k)$) or excluded (reducing $(n, k)$ to $(n, k - 1)$), terminating lexicographically on $(n, k)$. Setting \texttt{partitions n := partitionsBound n n}, we prove both completeness and duplicate-freeness:
\begin{gather*}
p \in \mathrm{partitions}(n) \iff \mathrm{IsPartition}(n, p) \quad (\texttt{mem\_partitions\_iff}),\\
\mathrm{Nodup}(\mathrm{partitions}(n)) \quad (\texttt{partitions\_nodup}).
\end{gather*}

\section{Ferrers Conjugation and Bounded-Part Duality}

For a partition $p$ and a column index $j \ge 1$, the height of column $j$ in the Ferrers diagram of $p$ is
\[
\mathrm{colCount}(j, p) = |\{i : p_i \ge j\}|.
\]
We define \texttt{conjFrom p j m} to emit the list $[\mathrm{colCount}(j, p), \dots, \mathrm{colCount}(j+m-1, p)]$, and define the Ferrers conjugate by
\[
\mathrm{conjugate}(p) := \mathrm{conjFrom}(p, 1, \mathrm{maxPart}(p)).
\]

\begin{theorem}[Properties and Involution of Ferrers Conjugation]
Let $p$ be a list of natural numbers.
\begin{enumerate}
\item $|\mathrm{conjugate}(p)| = \mathrm{maxPart}(p)$ (\texttt{conjugate\_length}), and $\sum \mathrm{conjugate}(p) = \sum p$ (\texttt{conjugate\_sum}).
\item If $\mathrm{AllPos}(p)$, then $\mathrm{maxPart}(\mathrm{conjugate}(p)) = |p|$ (\texttt{maxPart\_conjugate}).
\item If $\mathrm{IsPartition}(n, p)$, then $\mathrm{IsPartition}(n, \mathrm{conjugate}(p))$ (\texttt{conjugate\_isPartition}) and $\mathrm{conjugate}(\mathrm{conjugate}(p)) = p$ (\texttt{conjugate\_involutive}).
\end{enumerate}
\end{theorem}
\begin{proof}
Since $\mathrm{colCount}(j, p)$ is antitone in $j$, \texttt{conjugate p} is non-increasing. Its sum is evaluated via \texttt{sum\_conjFrom}: $\sum \mathrm{conjFrom}(p, 1, m) = \sum_{x \in p} \min(x, m)$, which equals $\sum p$ for $m = \mathrm{maxPart}(p)$. Positivity follows because for $1 \le j \le \mathrm{maxPart}(p)$, the maximum element itself contributes to column $j$.

The involution theorem rests on the index characterization (\texttt{le\_colCount\_iff}): for any non-increasing list $p$ and $i \ge 1$,
\[
i \le \mathrm{colCount}(c, p) \iff i - 1 < |p| \;\land\; c \le p_{i-1}.
\]
Summing this indicator over $c \in \{1, \dots, m\}$ with $m \ge \mathrm{maxPart}(p)$ yields $\mathrm{colCount}(i, \mathrm{conjugate}(p)) = p_{i-1}$ (\texttt{colCount\_conjFrom\_eq\_count}). Together with $|\mathrm{conjugate}(\mathrm{conjugate}(p))| = \mathrm{maxPart}(\mathrm{conjugate}(p)) = |p|$, list extensionality concludes $\mathrm{conjugate}(\mathrm{conjugate}(p)) = p$.
\end{proof}

Filtering \texttt{partitions n} gives duplicate-free enumerators \texttt{maxPartsPartitions n k} (parts $\le k$) and \texttt{maxLenPartitions n k} (length $\le k$). Applying \texttt{card\_eq\_of\_bij} with \texttt{conjugate} as its own inverse immediately yields the classical duality:

\begin{corollary}[Parts at Most $k$ vs.\ At Most $k$ Parts]
For all $n, k \in \mathbb{N}$, $|\mathrm{maxPartsPartitions}(n, k)| = |\mathrm{maxLenPartitions}(n, k)|$ (\texttt{parts\_le\_equiv\_len\_le}).
\end{corollary}

\section{Self-Conjugate Partitions and Distinct Odd Parts}

A partition $p$ of $n$ is \emph{self-conjugate} (\texttt{IsSelfConjugate n p}) if $\mathrm{conjugate}(p) = p$. A partition $q$ of $n$ is \emph{distinct odd} (\texttt{IsDistinctOdd n q}) if $q$ is duplicate-free and every part satisfies $x \equiv 1 \pmod 2$.

We formalize Sylvester's principal-hook folding bijection using two auxiliary operations:
\begin{itemize}
\item \texttt{decPos} decrements every part by $1$ and removes zeros, stripping the first column of a Ferrers diagram. On a nonempty self-conjugate partition $p = a :: t$, \texttt{decPos t} removes both the first row and first column (the principal hook of size $2a - 1$).
\item \texttt{wrapHook a inner} reconstructs $a :: (\mathrm{inner.map}(+1) \mathbin{++} \mathrm{replicate}(a - 1 - |\mathrm{inner}|, 1))$.
\end{itemize}
The mutually recursive maps are defined by
\begin{align*}
\mathrm{selfConjToDistinctOdd}([]) &= [], \\
\mathrm{selfConjToDistinctOdd}(a :: t) &= (2a - 1) :: \mathrm{selfConjToDistinctOdd}(\mathrm{decPos}\,t), \\
\mathrm{distinctOddToSelfConj}([]) &= [], \\
\mathrm{distinctOddToSelfConj}(h :: hs) &= \mathrm{wrapHook}\!\left(\tfrac{h+1}{2},\, \mathrm{distinctOddToSelfConj}(hs)\right).
\end{align*}

\begin{theorem}[Sylvester's Hook-Length Folding Bijection]
\leavevmode
\begin{enumerate}
\item If $\mathrm{IsSelfConjugate}(n, p)$, then $\mathrm{IsDistinctOdd}(n, \mathrm{selfConjToDistinctOdd}(p))$ (\texttt{selfConjToDistinctOdd\_spec}) and every hook is bounded above by $2\,\mathrm{maxPart}(p) - 1$.
\item If $\mathrm{IsDistinctOdd}(n, q)$, then $\mathrm{IsSelfConjugate}(n, \mathrm{distinctOddToSelfConj}(q))$ (\texttt{distinctOddToSelfConj\_spec}) and $2\,\mathrm{maxPart}(\mathrm{distinctOddToSelfConj}(q)) \le \mathrm{maxPart}(q) + 1$.
\item The two maps are mutual inverses on their respective domains (\texttt{distinctOddToSelfConj\_selfConjToDistinctOdd} and \texttt{selfConjToDistinctOdd\_distinctOddToSelfConj}), establishing $|\mathrm{selfConjugatePartitions}(n)| = |\mathrm{distinctOddPartitions}(n)|$ (\texttt{selfConj\_equiv\_distinctOdd}).
\end{enumerate}
\end{theorem}
\begin{proof}
For a self-conjugate partition $p = a :: t$, length/max-part duality gives $|p| = a$, so the principal hook contains $a + (a - 1) = 2a - 1$ cells. Lemma \texttt{colCount\_decPos} gives $\mathrm{colCount}(j, \mathrm{decPos}\,t) = \mathrm{colCount}(j+1, t)$ for $j \ge 1$, from which self-conjugacy of $p$ directly implies self-conjugacy of $\mathrm{decPos}\,t$, the strict bound $\mathrm{maxPart}(\mathrm{decPos}\,t) \le a - 1$, and the reconstruction identity $\mathrm{wrapHook}(a, \mathrm{decPos}\,t) = a :: t$ (\texttt{innerDiagram\_isSelfConjugate}). Conversely, \texttt{wrapHook\_isSelfConjugate} shows that wrapping a hook of arm length $a$ around a self-conjugate inner diagram with largest part $\le a - 1$ yields a self-conjugate partition of size $\sum \mathrm{inner} + (2a - 1)$ with largest part $a$. Induction on list length completes both inverse proofs, and \texttt{card\_eq\_of\_bij} yields the cardinality equality.
\end{proof}

\section{Generalized Glaisher's Bijection and Euler's Theorem}

Fix any modulus $d \ge 2$. A partition $q$ of $n$ is $d$-\emph{regular} (\texttt{IsNoDvdPartition d n q}) if no part is divisible by $d$ ($x \bmod d \ne 0$ for all $x \in q$). A partition $p$ of $n$ is $d$-\emph{bounded} (\texttt{IsMultLtPartition d n p}) if every natural number $x$ occurs strictly fewer than $d$ times ($\mathrm{count}_x(p) < d$).

In the private helper namespace \texttt{GlaisherHelpers}, we formalize unique $d$-adic factorization \texttt{factorOut d m}, returning $(k, r)$ with $m = d^k \cdot r$, $r > 0$, and $r \bmod d \ne 0$ (\texttt{factorOut\_spec}, \texttt{factorOut\_unique}). Using this, we define Glaisher's explicit forward and inverse maps:
\begin{itemize}
\item \texttt{explodePart d x}: given $(k, r) = \mathrm{factorOut}(d, x)$, emit $d^k$ copies of $r$. The forward map \texttt{multLtToNoDvd d p} applies \texttt{explodePart d} to every part via \texttt{flatMap} and sorts descending with \texttt{sortDesc}.
\item \texttt{baseDExpand d r pow c}: recursively expand multiplicity $c$ in base $d$, emitting $(c \bmod d)$ copies of $\mathrm{pow} \cdot r$ and continuing with scale $\mathrm{pow} \cdot d$ and quotient $\lfloor c / d \rfloor$. The inverse map \texttt{noDvdToMultLt d q} applies \texttt{baseDExpand d r 1 (q.count r)} to each distinct element $r$ in \texttt{dedupList q}, flattens, and sorts descending.
\end{itemize}

\begin{theorem}[Generalized Glaisher's Bijection]
For every $d \ge 2$ and every $n \in \mathbb{N}$:
\begin{enumerate}
\item \texttt{multLtToNoDvd d} maps partitions of $n$ into $d$-regular partitions of $n$ (\texttt{multLtToNoDvd\_isNoDvd}), and \texttt{noDvdToMultLt d} maps $d$-regular partitions of $n$ into $d$-bounded partitions of $n$ (\texttt{noDvdToMultLt\_isMultLt}).
\item For all $d$-bounded $p$ and $d$-regular $q$ of $n$,
\begin{gather*}
\mathrm{noDvdToMultLt}(d, \mathrm{multLtToNoDvd}(d, p)) = p,\\
\mathrm{multLtToNoDvd}(d, \mathrm{noDvdToMultLt}(d, q)) = q
\end{gather*}
(\texttt{noDvdToMultLt\_multLtToNoDvd}, \texttt{multLtToNoDvd\_noDvdToMultLt}).
\item Consequently, $|\mathrm{multLtPartitions}(d, n)| = |\mathrm{noDvdPartitions}(d, n)|$ (\texttt{glaisher\_bijection}).
\end{enumerate}
\end{theorem}
\begin{proof}
Define \texttt{divParts d p} to retain the parts of $p$ divisible by $d$ and divide each by $d$. A direct induction on $p$ yields the fundamental base-$d$ recurrence (\texttt{count\_multLtToNoDvd\_rec}): for every $r$ with $r \bmod d \ne 0$ and every positive list $p$,
\begin{align*}
\mathrm{count}_r(\mathrm{multLtToNoDvd}(d, p))
&= \mathrm{count}_r(p) \\
&\quad + d \cdot \mathrm{count}_r(\mathrm{multLtToNoDvd}(d, \mathrm{divParts}(d, p))).
\end{align*}
When every multiplicity in $p$ is $< d$, extracting the $k$-th base-$d$ digit by induction on $k$ gives
\[
\bigl(\lfloor \mathrm{count}_r(\mathrm{multLtToNoDvd}(d, p)) / d^k \rfloor\bigr) \bmod d = \mathrm{count}_{d^k \cdot r}(p)
\quad (\texttt{count\_multLtToNoDvd\_div\_pow\_mod\_allPos}).
\]
On the inverse side, uniqueness of \texttt{factorOut} implies that for $m = d^k \cdot r$ with $r \bmod d \ne 0$, only the block for $r$ in \texttt{dedupList q} contributes to $\mathrm{count}_m(\mathrm{noDvdToMultLt}(d, q))$, giving the exact same digit formula $\lfloor \mathrm{count}_r(q) / d^k \rfloor \bmod d$ (\texttt{count\_noDvdToMultLt\_eq}). This simultaneously proves that every multiplicity in $\mathrm{noDvdToMultLt}(d, q)$ is $< d$ and that $\mathrm{noDvdToMultLt}(d, \mathrm{multLtToNoDvd}(d, p))$ has the same multiplicities as $p$, hence equals $p$ by \texttt{nonInc\_eq\_of\_count\_eq}.

For the opposite inverse, strong induction on $c$ using \texttt{count\_multLtToNoDvd\_rec} and the scaling identity $\mathrm{baseDExpand}(d, r, d, c) = (\mathrm{baseDExpand}(d, r, 1, c)).\mathrm{map}(d \cdot)$ shows that exploding $\mathrm{baseDExpand}(d, r, 1, c)$ yields count $c$ at $r$ and $0$ at every other $s$ with $s \bmod d \ne 0$ (\texttt{count\_multLtToNoDvd\_baseDExpand}). Summing over \texttt{dedupList q} reproduces every multiplicity of $q$, concluding by \texttt{nonInc\_eq\_of\_count\_eq}.
\end{proof}

Specializing to $d = 2$, where $d$-bounded multiplicity is equivalent to \texttt{Nodup} (\texttt{isDistinct\_iff\_isMultLt2}) and $d$-regularity is equivalent to all parts being odd (\texttt{isOdd\_iff\_isNoDvd2}), we define \texttt{distinctToOdd := multLtToNoDvd 2} and \texttt{oddToDistinct := noDvdToMultLt 2}.

\begin{corollary}[Euler's Odd--Distinct Theorem]
For every $n \in \mathbb{N}$, \texttt{distinctToOdd} and \texttt{oddToDistinct} are sum-preserving mutual inverses between \texttt{IsDistinctPartition n} and \texttt{IsOddPartition n} (\texttt{oddToDistinct\_distinctToOdd}, \texttt{distinctToOdd\_oddToDistinct}), and therefore
\[
|\mathrm{distinctPartitions}(n)| = |\mathrm{oddPartitions}(n)| \quad (\texttt{euler\_odd\_distinct}).
\]
\end{corollary}

Concrete kernel-checked witnesses verify the maps directly in Section~10 of \texttt{IntegerPartitions.lean}: \texttt{conjugate [5, 3, 2, 1] = [4, 3, 2, 1, 1]}, \texttt{selfConjToDistinctOdd [5, 3, 2, 1, 1] = [9, 3]}, \texttt{distinctOddToSelfConj [9, 3] = [5, 3, 2, 1, 1]}, \texttt{distinctToOdd [6, 4] = [3, 3, 1, 1, 1, 1]}, and \texttt{oddToDistinct [3, 3, 1, 1, 1, 1] = [6, 4]}.

\section{Formal Verification and Axiom Audit}

All definitions and proofs in \texttt{IntegerPartitions.lean} (2{,}355 lines, 97{,}652 bytes) compile under Lean~4.37.1 (\texttt{commit 6be762c4573d467cf3159beda61a8e74cc269a36}) with exit code~0, zero warnings, zero \texttt{sorry}s, zero \texttt{native\_decide}, zero external imports, and zero custom axioms. Table~\ref{tab:axioms} lists a complete summary of the 27 \texttt{\#print axioms} declarations recorded verbatim in \texttt{anc/verification.log}.

\begin{table}[htbp]
\centering
\scriptsize
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Cardinality transfer & \texttt{card\_eq\_of\_bij} & \texttt{propext, Classical.choice, Quot.sound} \\
Uniqueness by count & \texttt{nonInc\_eq\_of\_count\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
Enumerator completeness & \texttt{mem\_partitions\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Enumerator duplicate-free & \texttt{partitions\_nodup} & \texttt{propext, Classical.choice, Quot.sound} \\
Conjugate is partition & \texttt{conjugate\_isPartition} & \texttt{propext, Classical.choice, Quot.sound} \\
Conjugate sum & \texttt{conjugate\_sum} & \texttt{propext, Classical.choice, Quot.sound} \\
Conjugate length & \texttt{conjugate\_length} & \texttt{propext} \\
Largest part of conjugate & \texttt{maxPart\_conjugate} & \texttt{propext, Classical.choice, Quot.sound} \\
Ferrers involution & \texttt{conjugate\_involutive} & \texttt{propext, Classical.choice, Quot.sound} \\
Parts $\le k$ vs.\ length $\le k$ & \texttt{parts\_le\_equiv\_len\_le} & \texttt{propext, Classical.choice, Quot.sound} \\
Hook fold soundness & \texttt{selfConjToDistinctOdd\_spec} & \texttt{propext, Classical.choice, Quot.sound} \\
Hook unfold soundness & \texttt{distinctOddToSelfConj\_spec} & \texttt{propext, Classical.choice, Quot.sound} \\
Hook inverse (left) & \texttt{distinctOddToSelfConj\_selfConjToDistinctOdd} & \texttt{propext, Classical.choice, Quot.sound} \\
Hook inverse (right) & \texttt{selfConjToDistinctOdd\_distinctOddToSelfConj} & \texttt{propext, Classical.choice, Quot.sound} \\
Self-conj.\ $\leftrightarrow$ distinct odd & \texttt{selfConj\_equiv\_distinctOdd} & \texttt{propext, Classical.choice, Quot.sound} \\
$d$-adic factorization & \texttt{GlaisherHelpers.factorOut\_spec} & \texttt{propext, Classical.choice, Quot.sound} \\
$d$-adic uniqueness & \texttt{GlaisherHelpers.factorOut\_unique} & \texttt{propext, Classical.choice, Quot.sound} \\
Glaisher forward sound & \texttt{multLtToNoDvd\_isNoDvd} & \texttt{propext, Classical.choice, Quot.sound} \\
Glaisher inverse sound & \texttt{noDvdToMultLt\_isMultLt} & \texttt{propext, Classical.choice, Quot.sound} \\
Glaisher inverse (left) & \texttt{noDvdToMultLt\_multLtToNoDvd} & \texttt{propext, Classical.choice, Quot.sound} \\
Glaisher inverse (right) & \texttt{multLtToNoDvd\_noDvdToMultLt} & \texttt{propext, Classical.choice, Quot.sound} \\
Generalized Glaisher & \texttt{glaisher\_bijection} & \texttt{propext, Classical.choice, Quot.sound} \\
Euler forward sound & \texttt{distinctToOdd\_isOdd} & \texttt{propext, Classical.choice, Quot.sound} \\
Euler inverse sound & \texttt{oddToDistinct\_isDistinct} & \texttt{propext, Classical.choice, Quot.sound} \\
Euler inverse (left) & \texttt{oddToDistinct\_distinctToOdd} & \texttt{propext, Classical.choice, Quot.sound} \\
Euler inverse (right) & \texttt{distinctToOdd\_oddToDistinct} & \texttt{propext, Classical.choice, Quot.sound} \\
Euler's odd--distinct & \texttt{euler\_odd\_distinct} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete 27-declaration Lean~4.37.1 kernel axiom audit of \texttt{IntegerPartitions.lean} (namespace \texttt{IntegerPartitions}; verbatim output in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).


\begin{thebibliography}{9}
\bibitem{euler1748}
L. Euler, \emph{Introductio in Analysin Infinitorum}, vol.~1, Chapter~16 (De partitione numerorum), Lausanne, 1748.
\bibitem{sylvester1882}
J.~J. Sylvester (with F. Franklin), ``A constructive theory of partitions, arranged in three acts, an interact and an exodian,'' \emph{Amer. J. Math.} \textbf{5} (1882), 251--330.
\bibitem{glaisher1883}
J.~W.~L. Glaisher, ``A theorem in partitions,'' \emph{Messenger of Math.} \textbf{12} (1883), 158--170.
\bibitem{andrews1998}
G.~E. Andrews, \emph{The Theory of Partitions}, Cambridge University Press, 1998.
\bibitem{andrews2004}
G.~E. Andrews and K. Eriksson, \emph{Integer Partitions}, Cambridge University Press, 2004.
\bibitem{stanley2012}
R.~P. Stanley, \emph{Enumerative Combinatorics}, vol.~1, 2nd ed., Cambridge University Press, 2012.
\bibitem{moura2021}
L. de Moura and S. Ullrich, ``The Lean 4 Theorem Prover and Programming Language,'' in \emph{CADE 28}, LNCS 12699, Springer, 2021, pp.~625--635.
\end{thebibliography}
\end{document}